\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.14in,textheight=8.75in,top=1.10in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{182D43}
\definecolor{teal}{HTML}{08625C}
\definecolor{muted}{HTML}{485E73}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
  pdftitle={Integral lifts of two pairings under rectangular maps},pdfauthor={David Gehring},
  pdfsubject={Four-legged tensors over the rational numbers}]{hyperref}
\fancypagestyle{opening}{\fancyhead{}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\lead}[1]{{\bfseries\color{teal}#1}\enspace}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vect}{\operatorname{vec}}
\newcommand{\ad}{\operatorname{adj}}
\newcommand{\TT}{^{\mathsf T}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\eto}[2]{\href{https://hexagonmath.org/pdf/2612.04265v4\#page=#1}{#2}}
\newcommand{\collier}[2]{\href{https://github.com/mikec-ai/math-research/blob/eb30c9866ca9ec26543083be3c0145526e217503/constructions/atg/#1}{#2}}
\newcommand{\ganz}[2]{\href{https://hexagonmath.org/pdf/2612.11016v1\#page=#1}{#2}}
\newcommand{\opening}[1]{\thispagestyle{opening}
  {\color{teal}\sffamily\small\bfseries ARITHMETIC TENSOR GEOMETRY\par}
  \vspace{5pt}{\color{ink}\LARGE\bfseries #1\par}
  \vspace{4pt}{\large David Gehring}\hfill
  {\small\color{muted}\href{https://github.com/skippyssk}{github.com/skippyssk}}\par
  \vspace{4pt}{\color{teal}\hrule height .8pt}\vspace{8pt}}
\newcommand{\credits}{\lead{Methods and authorship.}David Gehring directed the project and maintains the sources. OpenAI Codex and its delegated agents generated proofs, Lean code and text, searched the literature and checked the mathematics. The formal proofs use Lean 4.36.0 and Mathlib.}
\begin{document}
\opening{Integral lifts of two pairings\\under rectangular maps}

\lead{Abstract.}We determine when four rational maps can take a sum of two matchings to an integral tensor congruent to the third matching modulo an integer \(d>1\). The maps may change the alphabet size. On two output letters, three input letters permit exactly modulus two, whereas four input letters permit exact equality. A determinant of a block matrix detects the missing input dimension. Factoring a second determinant on product vectors then controls products of rational coefficients. We give a Lean proof of the classification.

\sect{The rectangular question}
There are three ways to pair four sites. In the order \(a,a',b,b'\), let
\[
 X_q(i,j,k,l)=[i=j][k=l],\qquad
 W_m(x,y,z,t)=[x=z][y=t]+[x=t][y=z],
\]
where brackets denote indicators. The two summands of \(W_m\) are added even where their supports overlap. All four input indices run over \(m\) letters, and the output indices over \(q\) letters.

Choose four arbitrary \(q\times m\) rational matrices \(A,B,C,D\). Write \(U=(A\otimes B\otimes C\otimes D)W_m\), so that
\begin{equation}\label{eq:image}
 U_{ijkl}=(AC\TT)_{ik}(BD\TT)_{jl}+(AD\TT)_{il}(BC\TT)_{jk}.
\end{equation}
A \emph{lift} means a choice for which \(U-X_q\) belongs to \(d\Z^{q^4}\). In particular \(U\) is integral. The maps may have denominators sharing factors with \(d\).

\begin{theorem}\label{th:class}
For integers \(m,q\ge2\) and \(d>1\), a lift exists if and only if
\[
                 q=2\quad\text{and}\quad (d=2\ \text{or}\ m\ge4).
\]
For \(q=2\) and \(m\ge4\) one can take \(U=X_2\).
\end{theorem}

\lead{Prior work.}Eto \cite[Remarks 7.14 and C.16]{eto} gives the binary permutation and asks for an algebraic explanation of the orbit obstruction at \(q=m\ge11\) modulo two. Mike Collier \cite{collier} gives the three-by-three minor argument for \(q\ge3\) and a stronger full-size theorem for grouped powers. His auxiliary bound allows \(m=3,q=2\), with sharpness at \(d=2\). We focus on what happens at precisely these unequal sizes for arbitrary \(d\). Our theorem concerns a single copy and an actual image.

\lead{Chronology.}Collier \href{https://github.com/mikec-ai/math-research/blob/5ea9c5d4b69a074e3a488be846f475cbf3ea8564/research-claims/atg-orbit.md}{posted the minor obstruction} on 20 December 2026. Our project records show an independent proof on 25 December 2026. We proved and formalized the rectangular classification on 1 January 2027 (US Eastern time) while reviewing this prior work.

\newpage
\sect{What the input dimension controls}

For \(q\ge3\), fix \(i=j\) in \eqref{eq:image}. The matrix on \(k,l\) is a sum of two outer products, of rank at most two. Every principal minor of size three therefore vanishes over \(\Q\). Yet such a minor is an integer congruent to \(1\) modulo \(d\) for a lift. This is the obstruction in \cite{collier}. We henceforth take \(q=2\) and use indices \(0,1\).

Write
\[
 G=\begin{pmatrix}M&O\\P&N\end{pmatrix}
   =\begin{pmatrix}A\\ B\end{pmatrix}
    \begin{pmatrix}C\TT&D\TT\end{pmatrix},\qquad
 a=\det M\det N,\quad b=\det O\det P .
\]
The rank of \(G\) is at most \(m\). Thus \(m\le3\) gives one scalar constraint, \(\det G=0\). The obstacle is to express it in terms of the integral output.

\lead{The crossed matrix.}Set \(K_{ik,jl}=U_{ijkl}\), ordering pairs as \(00,01,10,11\). In this order a lift satisfies \(K\equiv I_4\pmod d\). Vectorize \(2\times2\) matrices by rows and put
\[
 x=\vect M,\quad y=\vect N,\quad L_{ik,jl}=O_{il}P_{jk},\qquad
 K=xy\TT+L .
\]
For a four-vector \(w=\vect V\), let \(\Delta(w)=\det V\). Its polar form is \(v\TT Jw\), where
\[
 E=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 J=E\otimes E,\qquad 2\Delta(w)=w\TT Jw .
\]
Here \(J^2=I_4\) and \(\Delta(Jw)=\Delta(w)\). The matrix \(L\) sends \(\vect V\) to \(\vect(OV\TT P)\). Taking determinants shows that \(L\) scales \(\Delta\) by \(b\). Its transpose does too, since it sends \(\vect V\) to \(\vect(PV\TT O)\). Polarizing gives \(L\TT JL=LJL\TT=bJ\), including for singular blocks. Define
\[
 \lambda=x\TT JLJy,\qquad z=L\TT Jx+\Delta(x)y,\qquad
 h=\tfrac12\tr(JK\TT JK).
\]

\begin{lemma}\label{lem:invariants}
If \(\det G=0\), then
\[
 \lambda=a+b,\qquad h=3(a+b),\qquad \Delta(y)\Delta(z)=2a(a+b).
\]
For every product vector \(w=u\otimes v\), one has
\[
                     \Delta(Kw)=(y\TT w)(z\TT w).
\]
\end{lemma}

\begin{proof}
Expansion along the first two rows gives
\[
          0=\det G=a+b-\tr(\ad(M)O\ad(N)P)=a+b-\lambda.
\]
The last identity uses \(J\vect V=\vect(\ad(V)\TT)\).
Expanding \(K\TT JK\) gives \(bJ+zy\TT+yz\TT\), hence
\(h=2b+y\TT Jz=2b+\lambda+2a\). Evaluating on \(w\) with \(\Delta(w)=0\) gives the factorization. Finally the polar identity gives
\(\Delta(z)=\Delta(x)(b+\lambda+a)\), using \(\Delta(L\TT Jx)=b\Delta(x)\). Multiply by \(\Delta(y)\) and substitute \(\lambda=a+b\).
\end{proof}

\newpage
\sect{Divisibility without reducing the maps}

The factors \(y\TT w\) and \(z\TT w\) can have denominators. We need a divisibility statement that separates their coefficients. Three evaluations in each variable suffice.

\begin{lemma}\label{lem:grid}
Suppose \(y,z\in\Q^4\) and
\[
 (y\TT (u\otimes v))(z\TT (u\otimes v))\in d\Z
   \quad (u,v\in\{e_0,e_1,e_0+e_1\}).
\]
Then every product \(y_i z_j\) belongs to \(d\Z\). In particular
\(\Delta(y)\Delta(z)\in d^2\Z\).
\end{lemma}
\begin{proof}
For two linear forms with coefficients \(p_0,p_1\) and \(r_0,r_1\), suppose their product is in \(d\Z\) at the three listed vectors. Divide the first form by \(d\). The two diagonal products are now integers. The two cross products have integer sum by the third evaluation, and integer product by multiplying the diagonal products. Each is a rational root of a monic integer quadratic, hence an integer. Undo the division.

First fix \(v\) and separate the two \(u\)-indices by this argument. For each resulting pair of indices, apply it again in \(v\). This proves the assertion for all sixteen products. Each term of \(\Delta(y)\Delta(z)\) is a product of two such entries.
\end{proof}

\begin{proof}[Necessity in Theorem~\ref{th:class}]
The minor argument leaves \(q=2\). Suppose \(m\le3\) and take a lift. For an integral product vector \(w\), the vector \(Kw\) is integral and congruent to \(w\) modulo \(d\). Hence \(\Delta(Kw)\equiv\Delta(w)=0\pmod d\). By Lemmas~\ref{lem:invariants} and~\ref{lem:grid},
\[
                       2a(a+b)\in d^2\Z .
\]
Exchanging the last two output sites preserves the target. It interchanges \(M,N\) with \(O,P\), respectively, so \(2b(a+b)\in d^2\Z\) as well. Adding gives \(2(a+b)^2\in d^2\Z\).

The half-trace \(h\) is an integer polynomial in the entries of \(K\). In fact if \(k_{jl}\) are the columns of \(K\), it equals
\[
                k_{00}\TT Jk_{11}-k_{01}\TT Jk_{10}.
\]
Thus \(h\equiv 2\pmod d\) by evaluation at \(I_4\), even for even \(d\).
Since \(h=3(a+b)\), we have \(2(h/d)^2\in\Z\). The square of the reduced denominator of \(h/d\) divides \(2\), so \(d\mid h\). It follows that \(d\mid 2\), proving \(d=2\).
\end{proof}

\lead{Why one more input matters.}For example, with three input letters and two output letters the obstruction still works modulo four. Reducing this problem modulo two would lose the obstruction. The extra factor of \(d\) in Lemma~\ref{lem:grid} is what forces the full modulus to divide \(h\). With four input letters the block matrix \(G\) can instead have full rank.

\newpage
\sect{Constructions and verification}

\begin{proof}[Sufficiency in Theorem~\ref{th:class}]
Let \(q=2\). For \(d=2\), project onto the first two input labels and exchange \(0,1\) at sites \(a'\) and \(b'\) as in \cite[Remark 7.14]{eto}. The resulting tensor is
\[
                 X_2+2e_{0101}+2e_{1010}.
\]
Here \(e_{ijkl}\) is the coordinate vector in the four-site product basis.

For \(m=4\) take the stacked matrix with rows from \(A,B\) to be \(I_4\), and set
\[
         \begin{pmatrix} C\TT & D\TT \end{pmatrix}
         = \begin{pmatrix} E&I_2\\ I_2&E\end{pmatrix}.
\]
Equation~\eqref{eq:image} becomes
\(U_{ijkl}=E_{ik}E_{jl}+[i=l][j=k]=[i=j][k=l]\).
This gives exact equality for every modulus. For \(m>4\) pad all four matrices with zero columns.
\end{proof}

\lead{The orbit question.}For \(q=m=2\) the displayed permutation maps are invertible. For \(q=m\ge3\) even arbitrary maps fail. This recovers the single-copy orbit answer of \cite{collier}. With rectangular maps, the first input size allowing \(X_2\) exactly is four, since an exact image would in particular work modulo three. For the distinct controlled-sign problem after Eto's Corollary C.6, see David Ganz \cite[Corollary~1.2]{ganz}.

\lead{Formal statement.}The accompanying Lean theorem \code{PairingLift.classification} quantifies over four independent rational matrices and an integer output array. It uses the double sums in \code{SquareOrbit.imageW}, obtained by expanding the two matchings. The divisibility condition is on each output entry minus its target entry. The proof of \code{PairingLift.four} uses the same four matrices for all moduli.

\begingroup\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.31\linewidth}p{.64\linewidth}@{}}
\code{CZBlock.zero} & Rank factorization and block determinant.\\
\code{CZGrid.content} & Divisibility of the determinant product.\\
\code{CZBinary.modulus} & The binary obstruction for at most three inputs.\\
\code{PairingLift.lean} & Minor argument, witnesses, padding and classification.
\end{tabular}
\endgroup

\credits

\end{document}